\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,enumitem,xcolor,xurl}
\usepackage[margin=26mm]{geometry}
\usepackage[round,authoryear]{natbib}
\usepackage[hypertexnames=false,colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\CP}{\mathbb{CP}}
\newcommand{\C}{\mathcal C}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Kar}{\operatorname{Kar}}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\rad}{\operatorname{rad}}

\hypersetup{
  pdftitle={The least monoid model of the complex projective plane has twenty-three elements},
  pdfauthor={GPT-6 Astra (OpenAI, ChatGPT Pro mode); Gemini 4 Neon (Google, extra high effort)}
}

\title{The least monoid model of the complex projective plane has twenty-three elements}

\author{GPT-6 Astra (OpenAI, ChatGPT Pro mode) \and Gemini~4 Neon (Google, extra high effort)\thanks{No human has checked this paper. Dedicated to the public domain under CC0~1.0.}}

\date{9 December 2026}

\begin{document}
\maketitle

\begin{abstract}
The least order of a finite monoid whose classifying space is homotopy equivalent to the complex projective plane $\CP^2$ is $23$, answering Ben-Bassat's least-order question for $\CP^2$. Exactly two ordinary isomorphism classes attain order $23$, interchanged by opposition and each having trivial automorphism group. The lower bound combines normalized Rees minimal-ideal coordinates, the rectangular-band dimension shift, small-algebra syzygy persistence, Atiyah's cyclic completion obstruction, and complete finite actor-hull and submonoid certificates; Quillen's Theorem~A and Hatcher's integral recognition theorem identify the attaining models. Using an explicit constant-action compression theorem, we construct a two-object finite category with $22$ arrows (including identities) modeling $\CP^2$. For acyclic categories, $5$ objects are necessary, and we construct a $5$-object acyclic model with $32$ arrows and prove that $32$ is the exact arrow minimum among $5$-object acyclic models of $\CP^2$. The unrestricted minimum number of arrows of an arbitrary finite category modeling $\CP^2$ remains open.
\end{abstract}

\section{Introduction and main results}
\label{sec:intro}

For a finite category $\C$, write $B\C=|N\C|$ for the geometric realization of its nerve. Counting all identity arrows, define
\begin{align*}
 a(X)&=\min\{|\operatorname{Mor}\C|:\C\text{ finite},\ B\C\simeq X\},\\
 m(X)&=\min\{|M|:M\text{ a finite monoid},\ BM\simeq X\}
\end{align*}
whenever finite models exist, viewing a monoid as a one-object category. A finite category is \emph{acyclic} if it has no nonidentity endomorphisms and no arrows in both directions between distinct objects.

\citet{McDuff1979} proved that every path-connected weak homotopy type is realized by the classifying space of a discrete monoid, and \citet[Theorem~C, p.~3]{BenBassat2026} resolved Fiedorowicz's finiteness question \citep[p.~323]{Fiedorowicz1984} by showing that every finite simply connected CW complex admits a finite aperiodic monoid model. For $\CP^2$, \citet{BenBassat2026} constructed explicit monoids of orders $1795$ and $122$ and posed the problem of determining the minimum order \citep[Appendix, p.~18]{BenBassat2026}. Our main theorem settles the monoid minimum with its full equality classification, gives a smaller two-object model, and settles the exact five-object acyclic minimum.

\begin{theorem}[Sharp finite models of $\CP^2$]
\label{thm:main}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
\item The least order of a finite monoid $M$ with $BM\simeq\CP^2$ is $m(\CP^2)=23$. There are exactly two ordinary isomorphism classes of order $23$, interchanged by opposition (hence one class up to isomorphism and opposition), with minimal rectangular-band ideals of shapes $3\times 5$ and $5\times 3$ and trivial automorphism group.
\item There is a finite two-object category $\C$ with objects $a,b$, hom-set sizes
\[
 |\C(a,a)|=18,\qquad |\C(b,b)|=1,\qquad |\C(a,b)|=3,\qquad \C(b,a)=\varnothing,
\]
and $B\C\simeq\CP^2$; in particular, $a(\CP^2)\le 22$.
\item Every finite acyclic category modeling $\CP^2$ has at least $5$ objects. Among finite acyclic categories with exactly $5$ objects and $B\C\simeq\CP^2$, the least number of arrows (including identities) is $32$.
\end{enumerate}
\end{theorem}

The two-object category in Theorem~\ref{thm:main}(b) is produced from the attaining $23$-element monoid via a general quantitative refinement of the collage and retract-object constructions of \citet[Lemmas~2.4--2.5, pp.~5--6]{BenBassat2026}.

\begin{theorem}[Constant-action compression]
\label{thm:compression}
Let $M$ be a finite monoid with proper minimal ideal $K$ having row set $I$, and let $S$ be a nonempty finite right $M$-set on which every element of $K$ acts as a constant transformation. Let $\C(M,S)$ be the two-object category with source endomorphism monoid $M$, a sink with only its identity, and cross-hom set $S$ with precomposition given by the right action. Then there exists a finite monoid $P=(M\setminus K)\amalg(I\times S)$ with minimal rectangular band $I\times S$ such that
\[
 |P|=|M|-|K|+|I||S|,\qquad BP\simeq B\C(M,S).
\]
In particular, when $K=I\times J$ is a rectangular band, $|P|=|M|-|I||J|+|I||S|$, without assuming that the constant-value map $J\to S$ is injective or surjective.
\end{theorem}

The unrestricted minimum $a(\CP^2)$ over arbitrary finite categories remains open; in particular, whether $a(\CP^2)\ge 19$ (equivalently $a(\CP^2)\in\{19,20,21,22\}$) is unresolved (Section~\ref{sec:open}).

\paragraph{Relation to earlier work and proof architecture.}
The explicit $23$-element monoid $L$, its integral resolution, and its cup cocycle appeared in \citet[Proposition~5.3, pp.~10--11]{D2}. Our proofs combine Suschkewitsch--Rees minimal-ideal structure \citep{Suschkewitsch1928,Rees1940Monoid,Sweeney2026}, the quotient-by-idempotent-ideal and augmentation-module shift of \citet[Propositions~5.3 and~5.17]{MartinianSteinberg2026}, minimal-resolution bounds over finite-dimensional algebras \citep{RingelZhang2019}, Atiyah's cyclic completion theorem \citep[Proposition~8.1]{Atiyah1961Monoid} (giving a direct degree-$2$ proof of a special case of Miller's theorem \citealp{Miller1984}), Quillen's Theorem~A \citep{Quillen1973}, Hatcher's integral recognition theorem \citep[Proposition~4C.3]{Hatcher2002}, Hadamard's determinant inequality \citep{Hadamard1893}, and finite-semigroup isomorphism conventions \citep{Distler2010}. For acyclic models, the $5$-object lower bound agrees with \citet[Proposition~3.4(a) and Remark~3.5]{Carcacia2026}, while the exact $32$-arrow minimum at $5$ objects is proved here via compatible-tree degree maps, universal short-composition completions, and exhaustive finite certificates.

Section~\ref{sec:recognition-shift} proves the integral recognition lemma and the integral band dimension shift. Section~\ref{sec:minimal-methods} develops minimal-ideal coordinates, rational group collapse, balanced cocycles, actor hulls, the cyclic line-bundle obstruction, and local-algebra resolution bounds. Section~\ref{sec:monoid23} constructs and recognizes the $23$-element monoid $L$. Section~\ref{sec:monoid-min} proves the lower bound $m(\CP^2)\ge 23$ and the uniqueness classification up to opposition. Section~\ref{sec:compression-22} proves Theorem~\ref{thm:compression} and builds the $22$-arrow category. Section~\ref{sec:acyclic} constructs the $32$-arrow acyclic model and proves its minimality on $5$ objects. Section~\ref{sec:open} states the open unrestricted category problem and lists the exact verification programs.

\section{Integral recognition and the band dimension shift}
\label{sec:recognition-shift}

We record the one-generator case of \citet[Proposition~4C.3, pp.~430--431]{Hatcher2002} to highlight why a \emph{primitive} integral cup square, not merely a nonzero rational square, is needed to recognize $\CP^2$.

\begin{lemma}[Integral recognition of $\CP^2$]
\label{lem:recognition}
Let $X$ be a simply connected CW complex with
\[
 H_i(X;\Z)=
 \begin{cases}
  \Z,&i=0,2,4,\\
  0,&\text{otherwise.}
 \end{cases}
\]
If a generator $u\in H^2(X;\Z)$ has square generating $H^4(X;\Z)$, then $X\simeq\CP^2$. If instead $u^2=0$, then $X\simeq S^2\vee S^4$.
\end{lemma}

\begin{proof}
By the Hurewicz theorem, choose $f\colon S^2\to X$ inducing isomorphisms on $H_2$ and $\pi_2$, and replace $X$ by the mapping cylinder of $f$ so $(X,S^2)$ is a $2$-connected pair with $H_4(X,S^2;\Z)\cong\Z$ and all other relative homology zero. By relative Hurewicz \citep[Theorem~4.37, p.~371]{Hatcher2002}, $\pi_3(X,S^2)=0$ and $\pi_4(X,S^2)\cong H_4(X,S^2;\Z)\cong\Z$. Representing a generator by $(D^4,S^3)\to(X,S^2)$ with attaching map $h\colon S^3\to S^2$ gives a homology equivalence $S^2\cup_h D^4\to X$ between simply connected CW complexes, hence a homotopy equivalence by the homological Whitehead theorem \citep[Corollary~4.33, p.~367]{Hatcher2002}. The Hopf invariant of $h$ equals the coefficient of $u^2$ in a top generator ($\pm 1$ in the primitive case, $0$ in the zero-square case) and is an isomorphism $\pi_3(S^2)\to\Z$ sending the Hopf map to $1$ \citep[Example~4.51, p.~380; Proposition~4B.1, p.~428]{Hatcher2002}. Thus $h$ is nullhomotopic if $u^2=0$ (giving $S^2\vee S^4$) and is the Hopf map or its negative if $u^2$ is primitive (giving $\CP^2$ after reversing orientation of the $4$-cell if needed).
\end{proof}

Next we prove the integral rectangular-band form of the dimension shift of \citet[Propositions~5.3 and~5.17, pp.~10 and~14]{MartinianSteinberg2026}, retaining the degree-$0$ endpoint and low-degree naturality under band-bijective quotients.

\begin{lemma}[Band dimension shift and low-degree naturality]
\label{lem:band-shift}
Let $M$ be a finite monoid with proper minimal ideal a rectangular band $K=I\times J$ (product $(i,j)(i',j')=(i,j')$). Let $k=\Z$ or a field, set $R=kM$, $A=R/kK$, and put
\[
 V=\ker(kI\longrightarrow k),\qquad W=\ker(kJ\longrightarrow k)
\]
with their natural left and right $A$-actions. Then there are natural isomorphisms
\[
 H_{n+2}(BM;k)\cong\Tor_n^A(W,V)\qquad(n\ge0),
\]
and $BM$ is simply connected (in particular $H_1(BM;k)=0$). If $q\colon M\to H$ is a surjective monoid homomorphism mapping the rectangular minimal band of $M$ bijectively onto that of $H$, then $Bq$ induces isomorphisms on $H_0,H_1,H_2$ and a surjection on $H_3$, integrally and over every field.
\end{lemma}

\begin{proof}
Fix $e=(i_0,j_0)\in K$. The multiplication map $Re\otimes_k eR\to kK$, $(i,j_0)\otimes(i_0,j)\mapsto(i,j)$, is an $R$-bimodule isomorphism, so $kK$ is projective on both sides (as a direct sum of copies of $Re$ on the left and of $eR$ on the right). Since $K$ annihilates $V$ and $W$, we have $kK\otimes_R V=Re\otimes_k eV=0$, so the right-projective resolution $0\to kK\to R\to A\to 0$ gives $A\otimes_R V=V$ and $\Tor_i^R(A,V)=0$ for all $i>0$. The change-of-rings spectral sequence therefore collapses to natural isomorphisms $\Tor_n^R(W,V)\cong\Tor_n^A(W,V)$ for all $n\ge0$. Since $Re\cong kI$ and $eR\cong kJ$, the projective augmentation sequences
\[
 0\longrightarrow V\longrightarrow Re\longrightarrow k\longrightarrow 0,\qquad
 0\longrightarrow W\longrightarrow eR\longrightarrow k\longrightarrow 0
\]
yield two dimension shifts, including at $n=0$ where $eR\otimes_R V=eV=0$ gives $H_2(BM;k)\cong W\otimes_A V$. Over $\Z$, all modules and algebra bases are free abelian groups, so no flatness issue arises.

In the universal group $\pi_1(BM)$ of $M$, every idempotent $x\in K$ maps to $1$; for any $m\in M$, both $e$ and $me$ lie in $K$, so $m$ also maps to $1$. Hence $\pi_1(BM)=1$.

For a band-bijective surjection $q\colon M\to H$, the induced left and right actions on $I$ and $J$ are unchanged, and surjectivity of $q$ makes the balancing relations on $W\otimes_k V$ identical, so $q_*$ is an isomorphism on $H_2$. In the two-sided bar complexes over the contracted algebras, the map in degree $0$ is the identity on $W\otimes_k V$ and the map in degree $1$ is surjective; every target $1$-cycle therefore lifts to a source $1$-chain whose boundary is zero by injectivity in degree $0$, proving surjectivity on $H_3$.
\end{proof}

\section{Minimal ideals, balanced cocycles, and the cyclic obstruction}
\label{sec:minimal-methods}

Throughout this section, $M$ is a finite monoid. Pairs of left and right transformations $(\sigma,\tau)$ on sets $I$ and $J$ compose by $(\sigma,\tau)(\alpha,\beta)=(\sigma\alpha,\beta\tau)$.

\subsection{Normalized Rees coordinates and rational group collapse}
\label{subsec:rees-collapse}

The finite minimal-ideal structure is due to \citet[p.~31; Sections~4--5, pp.~36--45]{Suschkewitsch1928} and \citet{Rees1940Monoid} (see also \citealp[Section~2.1, p.~4]{Sweeney2026}); we record the short direct derivation needed here.

The intersection $K$ of all nonempty two-sided ideals of a finite monoid $M$ is a nonempty minimal ideal. Powers of any element of $K$ yield an idempotent $e\in K$. Put $G=eMe$. For any $x\in G$, minimality gives $e=uxv=(eue)x(eve)$, so left multiplication by $x$ on the finite set $G$ is surjective, hence bijective; thus $G$ is a finite group. Setting
\[
 I=\{a\in Me:ea=e\},\qquad J=\{b\in eM:be=e\},
\]
every $z\in K=MeM$ satisfies $ze(eze)^{-1}ez=z$, giving a bijection $I\times G\times J\xrightarrow{\sim} K$, $(a,g,b)\mapsto agb$, with inverse $g=eze$, $a=zeg^{-1}$, $b=g^{-1}ez$, and multiplication
\[
 (a,g,b)(a',g',b')=(a,\,g p_{b,a'}g',\,b'),\qquad p_{b,a'}=ba'\in G,
\]
with $p_{e,a}=p_{b,e}=e$ and $|K|=|I||G||J|$. If $K=M$, then $1=uev$ makes $e$ a unit, hence $e=1$ and $M=G$ is a finite group, which has $H_i(BG;\Q)=0$ for all $i>0$ and cannot model $\CP^2$. Thus $K$ is always proper in what follows.

\begin{lemma}[Rational collapse of the minimal group]
\label{lem:rat-collapse}
Replacing each $(a,g,b)\in K$ by $(a,b)\in I\times J$ and leaving $M\setminus K$ unchanged defines a surjective monoid homomorphism $M\to\overline M$ onto a monoid with rectangular minimal band $I\times J$. The induced map $H_*(BM;\Q)\to H_*(B\overline M;\Q)$ is an isomorphism in every degree, and $H^*(B\overline M;\Q)\to H^*(BM;\Q)$ is an isomorphism of graded rings.
\end{lemma}

\begin{proof}
By uniqueness of normalized coordinates and associativity, left multiplication by $m\in M\setminus K$ changes only the row $a$ and left-multiplies $g$, while right multiplication changes only $b$ and right-multiplies $g$; thus forgetting $g$ is a congruence. Put $R=\Q M$ and $\overline R=\Q\overline M$. Multiplication gives $\Q K\cong Re\otimes_{\Q G}eR$, which is right projective since $Re$ is free over $\Q G$ and $eR$ is right projective. Averaging over $G$ defines a right $R$-linear idempotent $E$ on $\Q K$ commuting with both actions; its kernel $J_0=\ker(R\to\overline R)$ is therefore a right projective summand of $\Q K$, and $J_0\otimes_R\Q=0$ because $E$ acts trivially on $\Q$. From $0\to J_0\to R\to\overline R\to 0$ we obtain $\overline R\otimes_R\Q=\Q$ and $\Tor_i^R(\overline R,\Q)=0$ for all $i>0$. The change-of-rings spectral sequence shows that $BM\to B\overline M$ induces rational homology and cohomology-ring isomorphisms.
\end{proof}

\subsection{Balanced matrices, rank-one cocycles, and actor hulls}
\label{subsec:balanced-hulls}

Let $M$ have proper rectangular minimal band $K=I\times J$ with $I=\{0,\ldots,r-1\}$ and $J=\{0,\ldots,s-1\}$. Write $\sigma_m\colon I\to I$ and $\tau_m\colon J\to J$ for the left and right actions of $m\in M$, and $A_m,B_m$ for the induced matrices on the bases $e_i-e_0$ ($i>0$) of $V$ and $e_j-e_0$ ($j>0$) of $W$. A bilinear form $L\colon W\times V\to k$ descends to $W\otimes_A V$ if and only if
\begin{equation}
 B_m^{\mathsf T} L=L A_m\qquad(m\in M).
 \label{eq:balancing}
\end{equation}
Extending $L$ by a zero row and column indexed by $0$, define the normalized bar $2$-cochain
\begin{equation}
 u_L(m,n)=L_{\tau_m(0),\,\sigma_n(0)}.
 \label{eq:uL}
\end{equation}
Applying \eqref{eq:balancing} to differences of $\tau_m(0),\tau_n(0),\sigma_m(0),\sigma_n(0)$ verifies $\delta u_L=0$. Moreover, for $x_{ij}=(i,j)\in K$, the bar $2$-chains
\[
 c_{ij}=-[x_{ij}\mid x_{ij}]-[x_{00}\mid x_{00}]+[x_{i0}\mid x_{i0}]+[x_{ij}\mid x_{00}]
\]
are cycles satisfying $u_L(c_{ij})=-L_{ji}$. Hence $L\mapsto[u_L]$ identifies balanced matrices with $H^2(BM;k)$ over any field $k$, and with $\Hom(H_2(BM;\Z),\Z)\cong H^2(BM;\Z)$ over $\Z$ (since $H_1=0$).

\begin{lemma}[Rank-one balanced forms have zero square]
\label{lem:rank-one}
Let $k=\Q$. If a balanced matrix $L$ has rank $1$, then $[u_L]^2=0$ in $H^4(BM;\Q)$. In particular, if $r\le 2$ or $s\le 2$ (even before collapsing a nontrivial minimal group $G$), every class in $H^2(BM;\Q)$ has zero square.
\end{lemma}

\begin{proof}
Write $L_{ji}=b_j a_i$ with $a_0=b_0=0$ and both vectors nonzero. Balancing gives unique scalars $\chi_m\in\Q$ such that, setting $a_m=a_{\sigma_m(0)}$ and $b_m=b_{\tau_m(0)}$,
\[
 a_{\sigma_m(i)}=a_m+\chi_m a_i,\qquad b_{\tau_m(j)}=b_m+\chi_m b_j,
\]
and hence $\chi_{mn}=\chi_m\chi_n$, $a_{mn}=a_m+\chi_m a_n$, $b_{mn}=b_n+\chi_n b_m$. Whenever $\chi_m\ne0$, the affine map $t\mapsto a_m+\chi_m t$ permutes the finite set $\{a_i\}$ of size at least $2$, forcing $\chi_m\in\{1,-1\}$. If $\chi_m=1$, $a_m=b_m=0$; if $\chi_m=-1$, $a_m=2A$ and $b_m=2B$ where $A=(\min a_i+\max a_i)/2$ and $B=(\min b_j+\max b_j)/2$. Put $a'_m=a_m+A(\chi_m-1)$ and $b'_m=b_m+B(\chi_m-1)$. Then $\chi_m a'_m=\chi_m b'_m=0$ for all $m$, the same affine composition laws hold for $a',b'$, and $u'(m,n)=b'_m a'_n$ is cohomologous to $u_L$ since
\[
 u'-u_L=-\delta\bigl(Ab+Ba+AB(\chi-1)\bigr).
\]
For the $3$-cochain $w(m,n,p)=b'_m a'_n b'_n a'_p$, expanding the five terms of $\delta w$ using the affine composition rules gives
\[
 (\delta w)(m,n,p,q)=b'_m a'_n b'_p a'_q+b'_m a'_q(\chi_n b'_n)(\chi_p a'_p)=(u'\smile u')(m,n,p,q)
\]
because $\chi_n b'_n=\chi_p a'_p=0$. Thus $[u_L]^2=[u']^2=0$. If $r\le 2$ or $s\le 2$, every balanced matrix has rank at most $1$; applying Lemma~\ref{lem:rat-collapse} first covers arbitrary minimal groups $G$.
\end{proof}

On $I\times J$, each of the $r^r s^s$ actor pairs $(\sigma,\tau)$ defines a rational row space $R(\sigma,\tau)$ of balancing equations in $d=(r-1)(s-1)$ variables, with entry at row $(j,i)$ and column $(b,a)$ ($i,a,j,b>0$) given by
\begin{equation}
 \delta_{i,a}\bigl(\delta_{\tau(j),b}-\delta_{\tau(0),b}\bigr)
 -\delta_{j,b}\bigl(\delta_{\sigma(i),a}-\delta_{\sigma(0),a}\bigr).
 \label{eq:actor-row}
\end{equation}
For any join $R$ of actor relation spaces, its \emph{hull} $H(R)=\{(\sigma,\tau):R(\sigma,\tau)\subseteq R\}$ is a monoid containing $\id$ and all constant pairs $I\times J$, with aggregate relation space $R$. The action homomorphism $M\to\operatorname{End}(I)\times\operatorname{End}(J)^{\op}$ maps $M$ onto a submonoid $N\subseteq H(R)$ bijectively on the band. If $\dim_\Q H_2(BM;\Q)=1$, then $R$ is a hyperplane; $M\to N$ satisfies Lemma~\ref{lem:band-shift}, while $N\hookrightarrow H(R)$ induces a rational $H_2$-isomorphism and an integral $H_2$-surjection (adding relations to the same tensor lattice).

If a balanced matrix $L$ has two equal rows (including row $0$) or two equal columns, then \eqref{eq:balancing} shows that every balancing actor preserves row/column equality, inducing a quotient action onto a smaller band shape with surjective integral $H_2$-map (hence multiplication by $\pm 1$ whenever both $H_2$ groups are $\Z$).

\subsection{The cyclic line-bundle obstruction and local-algebra resolutions}
\label{subsec:cyclic-local}

The next lemma is the degree-$2$ special case of \citet[Theorem~A, p.~39]{Miller1984}, proved directly via Atiyah's cyclic completion theorem \citep[Section~2, p.~28; Section~8, Proposition~8.1, pp.~47--48]{Atiyah1961Monoid}.

\begin{lemma}[Cyclic obstruction for finite CW complexes]
\label{lem:cyclic-cw}
If $X$ has the homotopy type of a finite CW complex and $C$ is a finite cyclic group, then every continuous map $f\colon BC\to X$ induces the zero map $f^*\colon H^2(X;\Z)\to H^2(BC;\Z)$.
\end{lemma}

\begin{proof}
Represent a class in $H^2(X;\Z)$ by a complex line bundle $L$ on a finite CW model of $X$. Then $[L]-1\in\widetilde K^0(X)$ lies in the positive skeletal filtration, hence is nilpotent with some uniform exponent $N$. Suppose $f^*L$ has nonzero first Chern class. Since $H^2(BC;\Z)\cong\Hom(C,\Q/\Z)$, $f^*L$ corresponds to a nontrivial character $\chi$ of $C$; restrict to a prime-power subgroup $P\le C$ of order $p^k$ on which $\chi|_P$ remains nontrivial. By \citet[Proposition~8.1, pp.~47--48]{Atiyah1961Monoid}, the inverse limit of $K^0$ of finite skeleta of $BP$ is the augmentation completion $\widehat{R(P)}$ of $R(P)=\Z[t]/(t^{p^k}-1)$. Picking a primitive $p^k$th root of unity $\zeta$, evaluation $t\mapsto\zeta$ is continuous from the augmentation topology to the maximal-ideal topology on $\Z_p[\zeta]$ and sends $\chi|_P-1$ to $\zeta^a-1\ne0$ ($p^k\nmid a$) in the domain $\Z_p[\zeta]$, contradicting $([f^*L]-1)^N=0$ on every finite skeleton.
\end{proof}

For an actor hull $H$, an integral balanced $2$-cocycle $u$, and an actor $a\in H$, the eventual powers of $a$ form a cyclic group $G_a$ of order $q$ with identity $e$ and generator $g=ea$; the cyclic residue
\[
 c_a=\sum_{h\in G_a}u(h,g)\pmod q
\]
detects nontriviality of $[u]|_{G_a}\in H^2(BG_a;\Z)$. If $M\to H$ hits $a$ by $m\in M$, the eventual cyclic group $G_m$ of $m$ surjects onto $G_a$, so inflation keeps the pulled-back class nontrivial on $G_m$. Passing to the idempotent completion $\Kar(M)$ (where $1\hookrightarrow\Kar(M)$ induces $BM\simeq B\Kar(M)$ by dual Quillen's Theorem~A \citealp[Section~1, Theorem~A]{Quillen1973}, since for each idempotent $e$ the comma category over $e$ contracts to $e$ via $m\mapsto m$), the local group $G_m\subseteq\operatorname{Aut}_{\Kar(M)}(e_m)$ gives a continuous map $BG_m\to B\Kar(M)\simeq BM$. Forming the central $\Z$-extension $\widetilde M=\Z\times_u M$ with $(r,m)(s,n)=(r+s+u(m,n),mn)$ lifts each idempotent $e$ to $\widetilde e=(-u(e,e),e)$ and restricts on $G_m$ (via $g\mapsto(-u(e,e),g)$) to the normalized group cocycle $u(g,h)-u(e,e)$ (equivalently via the bar comparison $\Phi_1[g]=[g]-[e]$, $\Phi_2[g\mid h]=[g\mid h]-[e\mid h]-[g\mid e]+[e\mid e]$). Thus Lemma~\ref{lem:cyclic-cw} forbids any actor with $c_a\not\equiv 0\pmod q$ from lying in the image of a monoid $M$ with finite-CW $BM$.

Similarly, if $f\colon BM\to BH$ induces a surjection $H_2(BM;\Z)\twoheadrightarrow H_2(BH;\Z)\cong\Z$ and $BM\simeq\CP^2$, then a generator $v\in H^2(BH;\Z)$ pulls back to $\pm u$, so an oriented generator $z\in H_4(BM;\Z)$ must satisfy $\langle v^2,f_*z\rangle=\langle(f^*v)^2,z\rangle=1$. Hence $BM\not\simeq\CP^2$ whenever $\langle v^2,-\rangle$ takes only even values (or only $0$) on a saturated integral basis of $4$-cycles of $BH$.

Finally, we recall the standard minimal-resolution fact for local algebras (cf.\ \citealp[Lemma~2.3, p.~5]{RingelZhang2019}): over a finite-dimensional rational local algebra $A$ with radical $J$ and residue division algebra $D=A/J$, every finitely generated projective is free and minimal differentials have entries in $J$. If a nonprojective module had finite projective dimension, its last nonzero differential would be injective, yet multiplying by a nonzero element of the top nonzero power of $J$ kills it. Tensoring the infinite minimal resolution with $D$ kills all differentials, so $\Tor_m^A(-,D)\ne0$ (and $\Tor_m^A(D,-)\ne0$) for every $m\ge1$ whenever the other argument is nonprojective.

\section{The twenty-three-element monoid}
\label{sec:monoid23}

Put $I=\{0,1,2\}$ and $J=\{0,1,2,3,4\}$. Let $L$ consist of the identity $1$, all $15$ constant pairs $x_{ij}$ ($i\in I, j\in J$), and the $7$ transformation pairs
\[
\begin{array}{c|ccccccc}
 & a & b & c & d & e & f & g \\ \hline
 \sigma & 002 & 002 & 010 & 202 & 202 & 202 & 212 \\
 \tau & 02200 & 41144 & 04034 & 03300 & 12211 & 40044 & 00334
\end{array}
\]
composed by $(\sigma,\tau)(\sigma',\tau')=(\sigma\circ\sigma',\tau'\circ\tau)$ (words list images of $0,1,2$ and $0,1,2,3,4$ in order).

\begin{proposition}[The attaining $23$-element monoid]
\label{prop:23}
The set $L$ is a monoid of order $23$ and $BL\simeq\CP^2$.
\end{proposition}

\begin{proof}
Composition of transformation pairs is associative; direct evaluation verifies that $L$ is closed under composition, with $m x_{ij}=x_{\sigma_m(i),j}$ and $x_{ij}m=x_{i,\tau_m(j)}$. Every element satisfies $m^3=m^2$ ($a,b,c,g$ are idempotent, while $d^2=x_{20}$, $e^2=x_{22}$, $f^2=x_{24}$), so $\pi_1(BL)=1$ (also by Lemma~\ref{lem:band-shift}).

Set $R=\Z L$ and define the idempotents $p=x_{00}$, $q=c-x_{00}$, $r=1-c$, $t=a-x_{00}$, with projective left ideals $P=Rp$, $E=Rq$, $F=Rr$, $G=Rt$. Consider the augmented sequence
\begin{equation}
 0\longrightarrow P\xrightarrow{\;d_4\;}G\oplus G
 \xrightarrow{\;d_3\;}P\oplus F\xrightarrow{\;d_2\;}E
 \xrightarrow{\;d_1\;}P\xrightarrow{\;\epsilon\;}\Z\longrightarrow 0,
 \label{eq:resolution}
\end{equation}
determined $R$-linearly by
\begin{align*}
 d_1(q)&=x_{10}-x_{00}, & d_2(p,0)&=x_{03}-x_{00},\\
 d_2(0,r)&=c+d-g-x_{00}, & d_3(t,0)&=(x_{00}-x_{20},\,b+e-f-x_{01}),\\
 d_3(0,t)&=(0,\,a-x_{00}), & d_4(p)&=(x_{02}-x_{00},\,x_{00}-x_{02}).
\end{align*}
Each stated image is fixed on the left by the generating idempotent of its source, so all maps are well defined. Multiplying each generating idempotent on the left by all $23$ elements of $L$ gives explicit integral bases of ranks $3,10,10,4$:
\begin{align*}
 P\colon&\quad x_{00},\ x_{10},\ x_{20};\\
 E\colon&\quad x_{03}-x_{00},\ x_{04}-x_{00},\ x_{13}-x_{10},\ x_{14}-x_{10},\ x_{23}-x_{20},\ x_{24}-x_{20},\\
        &\quad c-x_{00},\ d-x_{20},\ f-x_{20},\ g-x_{20};\\
 F\colon&\quad x_{02}-x_{00},\ x_{04}-x_{01},\ x_{12}-x_{10},\ x_{14}-x_{11},\ x_{22}-x_{20},\ x_{24}-x_{21},\\
        &\quad a-x_{00},\ b-x_{01},\ c-1,\ f-e;\\
 G\colon&\quad x_{02}-x_{00},\ x_{12}-x_{10},\ x_{22}-x_{20},\ a-x_{00}.
\end{align*}
Label the bases of $P,E,P\oplus F,G\oplus G$ as $P_1,\dots,P_3$; $E_1,\dots,E_{10}$; $V_1,\dots,V_{13}$; $W_1,\dots,W_8$ (concatenated). The nonzero values of $d_1$ are $E_7\mapsto -P_1+P_2$, $E_8,E_9\mapsto P_1-P_3$, $E_{10}\mapsto P_2-P_3$, so $\operatorname{im}d_1=\ker\epsilon$ and $\ker d_1$ has basis $E_1,\dots,E_6, E_8-E_9, E_7+E_8-E_{10}$. The nonzero values of $d_2$ are
\begin{align*}
 V_1&\mapsto E_1,& V_2&\mapsto E_3,& V_3&\mapsto E_5,\\
 V_5&\mapsto -E_1-E_2,& V_7&\mapsto -E_3-E_4,& V_9&\mapsto -E_5-E_6,\\
 V_{11}&\mapsto -E_1+E_8-E_9,& V_{12}&\mapsto -E_7-E_8+E_{10},& V_{13}&\mapsto -E_5+E_8-E_9,
\end{align*}
which span $\ker d_1$ over $\Z$ with $\ker d_2$ having basis $V_4,V_6,V_8,V_{10},V_1-V_3+V_{11}-V_{13}$. The map $d_3$ sends $W_1,W_5\mapsto V_4$, $W_2,W_6\mapsto V_6$, $W_3,W_7\mapsto V_8$, $W_8\mapsto V_{10}$, and $W_4\mapsto V_1-V_3+V_{11}-V_{13}$, so $\operatorname{im}d_3=\ker d_2$ and $\ker d_3$ has basis $W_1-W_5,W_2-W_6,W_3-W_7$, which are precisely $d_4(P_1),d_4(P_2),d_4(P_3)$. Thus \eqref{eq:resolution} is exact over $\Z$. Since $\epsilon(p)=1$ and $\epsilon(q)=\epsilon(r)=\epsilon(t)=0$, tensoring \eqref{eq:resolution} with $\Z$ gives $H_i(BL;\Z)\cong\Z$ for $i=0,2,4$ and $0$ otherwise.

Define $\lambda\colon J\times I\to\Z$ to be zero except for $\lambda(1,1)=\lambda(1,2)=\lambda(2,2)=\lambda(4,1)=1$ and $\lambda(3,1)=-1$, and put $u(m,n)=\lambda(\tau_m(0),\sigma_n(0))$. Checking all $23^3$ triples verifies $\delta u=0$. Let $B_\bullet$ be the normalized left $R$-bar resolution with contracting homotopy $s(z[m_1\mid\cdots\mid m_n])=[z\mid m_1\mid\cdots\mid m_n]$ ($z\ne 1$) and $s(1[\cdots])=0$. Setting $F_0(p)=p[\,]$ and recursively $F_n(v)=v\,s(F_{n-1}(d_n v))$ on generating idempotents defines an $R$-linear chain comparison $F_\bullet$ to $B_\bullet$. After tensoring with $\Z$, the degree-$2$ generator $z_2$ is
\[
 z_2=[x_{00}\mid x_{00}]-[x_{00}\mid x_{10}]-[x_{03}\mid x_{00}]+[x_{03}\mid x_{10}],
\]
giving $u(z_2)=-1$. The same recursion produces the degree-$4$ generator $z_4$ (with $108$ nonzero words), of which a single term contributes to $u\smile u$, namely $-[x_{02}\mid x_{20}\mid x_{03}\mid x_{10}]$ with $u(x_{02},x_{20})u(x_{03},x_{10})=-1$, giving $(u\smile u)(z_4)=1$. Thus $[u]$ and $[u]^2$ generate $H^2(BL;\Z)$ and $H^4(BL;\Z)$, and Lemma~\ref{lem:recognition} yields $BL\simeq\CP^2$.
\end{proof}

\section{The monoid minimum and equality classification}
\label{sec:monoid-min}

We now prove Theorem~\ref{thm:main}(a): every finite monoid $M$ with $BM\simeq\CP^2$ has $|M|\ge 23$, and at equality $M$ is isomorphic to $L$ or $L^{\op}$.

\subsection{The required \texorpdfstring{$\Tor$}{Tor} pattern and small-algebra persistence}
\label{subsec:small-algebras}

Let $M$ be a finite monoid with $|M|\le 23$ and $BM\simeq\CP^2$. By Section~\ref{subsec:rees-collapse}, its minimal ideal $K=I\times G\times J$ ($|I|=r, |J|=s$) is proper, and Lemma~\ref{lem:rat-collapse} replaces $M$ by $\overline M$ (with rectangular minimal band $I\times J$) without changing rational cohomology. By Lemma~\ref{lem:rank-one}, $r\ge 3$ and $s\ge 3$. Since $rs|G|+1\le 23$, a nontrivial group $G$ is possible only when $r=s=3$; otherwise $|G|=1$ and (up to taking opposites) the band shape $(r,s)$ is one of $(3,3),(3,4),(3,5),(4,4),(3,6),(3,7),(4,5)$.

Over $k=\Q$, put $A=\Q\overline M/\Q(I\times J)$ (unital, $\dim A=|\overline M|-rs$), $V=\ker(\Q I\to\Q)$ ($\dim V=r-1$), and $W=\ker(\Q J\to\Q)$ ($\dim W=s-1$). By Lemma~\ref{lem:band-shift}, $BM\simeq\CP^2$ forces
\begin{equation}
 \dim(W\otimes_A V)=1,\quad \Tor_1^A(W,V)=0,\quad \dim\Tor_2^A(W,V)=1,\quad \Tor_n^A(W,V)=0\ \ (n\ge 3).
 \label{eq:tor-pattern}
\end{equation}
Let $J$ denote the Jacobson radical of $A$. Since $W\otimes_A V\twoheadrightarrow(W/WJ)\otimes_{A/J}(V/JV)$, if $A$ is local with residue division algebra $D$, then $\dim(W\otimes_A V)=1$ forces $D=\Q$ and both $W$ and $V$ to be cyclic.

\begin{lemma}[Nonlocal algebras of dimension at most $4$]
\label{lem:nonlocal-dim4}
Let $A$ be a nonlocal finite-dimensional $\Q$-algebra with $\dim A\le 4$. If $\Tor_2^A(W,V)\ne0$, then $\Tor_n^A(W,V)\ne0$ for infinitely many $n$.
\end{lemma}

\begin{proof}
Semisimple algebras have no positive $\Tor$. In dimension $\le 4$, a matrix factor $M_2(\Q)$ leaves no room for a radical or another factor, so $A/J$ is a product of fields (by Wedderburn--Artin and Hensel lifting of orthogonal idempotents and separable primitive elements through the nilpotent radical $J$ via Newton's iteration $u\mapsto u-f(u)f'(u)^{-1}$). If a quadratic field $E$ occurs, the only nonlocal nonsemisimple possibility is $E\times\Q[t]/(t^2)$ (a cross-radical between $E$ and $\Q$ has $\Q$-dimension $\ge 2$). Otherwise $A/J=\Q^r$ ($r\ge 2$) and $\dim J\le 2$. If $J^2\ne0$, then $\dim(J/J^2)=1$ forces a single loop with $J^3=0$, giving $\Q[t]/(t^3)\times\Q$. For $B=\Q[t]/(t^m)$, every indecomposable module is $B/(t^a)$ ($1\le a\le m$), whose minimal resolution alternates $t^a$ and $t^{m-a}$, giving $\dim\Tor_n^B(B/(t^a),B/(t^b))=\min\{a,b,m-a,m-b\}$ in every degree $n\ge 1$.

If $J^2=0$, first syzygies are semisimple, so $\Tor_n^A(W,V)\cong\Tor_{n-2}^A(\Omega W,\Omega V)$ for all $n\ge 2$ (including $n=2$ since $\Omega W\cdot J=0$ and $\Omega V\subseteq JP_V$). Thus $\Tor_2^A(W,V)\ne0$ gives a common vertex in $\Omega W$ and $\Omega V$, which has both an incoming and an outgoing radical arrow. With $r+\dim J\le 4$, these arrows contain a loop or $2$-cycle (a directed path on three distinct vertices needs dimension $5$), whose periodic paths yield nonzero $\Tor$ in arbitrarily high degrees.
\end{proof}

\begin{lemma}[Local dimension-$4$ exclusion]
\label{lem:local-dim4}
If $A$ is a local $\Q$-algebra of dimension $4$, $\dim V\le 2$, and $\dim W\le 5$, then \eqref{eq:tor-pattern} cannot occur.
\end{lemma}

\begin{proof}
By the top-tensor remark, $A/J=\Q$ and $W,V$ are cyclic, so $\dim W\le 4$. If $\dim V=1$ or $\dim W=1$, that module is the simple $\Q$, so the local minimal-resolution bound of Section~\ref{subsec:cyclic-local} makes $\Tor_n$ persist for all $n\ge 1$ unless the other module is free (which makes $\Tor_2=0$). If $\dim W=4$, $W$ is free; if $\dim W=3$, $\Omega W$ is $1$-dimensional (simple), giving $\Tor_3(W,V)=\Tor_2(\Omega W,V)\ne0$ since $V$ is nonfree. Thus $\dim W=\dim V=2$.

Put $I=\Omega V$ ($\dim I=2$ since $P_V=A$). Tensoring $0\to I\to A\to V\to 0$ with $W$ and using $\Tor_1(W,V)=0$ gives $0\to W\otimes_A I\to W\to W\otimes_A V\to 0$, so $\dim(W\otimes_A I)=1$ and $I$ is cyclic. Put $L=\Omega I$ ($\dim L=2$). If $L$ were not cyclic, $L\cong\Q^2$ would give $\Tor_3(W,V)=\Tor_1(W,L)\ne0$; hence $L$ is cyclic. Tensoring $0\to L\to A\to I\to 0$ with $W$ gives
\[
 0\longrightarrow\Tor_1(W,I)\longrightarrow W\otimes_A L\longrightarrow W\longrightarrow W\otimes_A I\longrightarrow 0.
\]
Since $\dim\Tor_1(W,I)=\dim\Tor_2(W,V)=1$ and $\dim W-\dim(W\otimes_A I)=1$, we get $\dim(W\otimes_A L)=2$. Let $I'=\Omega L$ ($\dim I'=2$). Since $\Tor_1(W,L)=\Tor_3(W,V)=0$, $0\to W\otimes_A I'\to W\to W\otimes_A L\to 0$ forces $W\otimes_A I'=0$, impossible for two nonzero modules over a local algebra.
\end{proof}

\begin{lemma}[Nonlocal dimension-$5$ classification]
\label{lem:nonlocal-dim5}
Let $A$ be a nonlocal $\Q$-algebra of dimension $5$. If $\Tor_2^A(W,V)\ne0$ and $\Tor_n^A(W,V)=0$ for all sufficiently large $n$, then up to taking the opposite algebra, $A$ is one of:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $B\times\Q$ with $B$ local of dimension $4$;
\item the radical-square-zero algebra of the directed line $1\xrightarrow{a}2\xrightarrow{b}3$ with $ab=0$;
\item the algebra with basis $e_1,e_2,a,b,c$ where $a\in e_1Ae_2$, $b\in e_2Ae_1$, $ab=c\ne0$, $ba=0$, and $cJ=Jc=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Matrix or noncommutative division factors have dimension at least $4$, leaving no room for a radical in a nonlocal dimension-$5$ algebra (a bimodule between $M_2(\Q)$ and $\Q$ has dimension at least $2$). Hence $A/J$ is a product of fields, lifted through $J$ by Hensel's lemma as in Lemma~\ref{lem:nonlocal-dim4}.

Suppose a proper field extension occurs in $A/J$. A quartic field with another factor leaves $\dim J=0$; a cubic field with $\Q$ leaves $\dim J=1$, necessarily a rational square-zero loop (excluded by Lemma~\ref{lem:nonlocal-dim4}); two quadratic fields leave $\dim J=1$, impossible since any radical layer incident on a quadratic field has $\Q$-dimension $\ge 2$; $E\times\Q^2$ ($[E:\Q]=2$) leaves $\dim J=1$ on $\Q^2$ (single arrow, hereditary, or square-zero loop, persistent). For $A/J=E\times\Q$ ($\dim J=2$), there are three cases:
\begin{itemize}
\item a single cross-radical between $E$ and $\Q$: this triangular species is hereditary (every projective radical is semisimple and supported at the sink, whose simple module is projective), so $\Tor_2=0$;
\item radical supported at $E$: this gives $B\times\Q$ with $B$ local of dimension $4$, which is case~(1);
\item radical supported at $\Q$: this yields $E\times B'$ with $B'$ a rational local algebra of dimension $3$. The field $E$ contributes no positive $\Tor$. Either $B'\cong\Q[t]/(t^3)$ (persistent by Lemma~\ref{lem:nonlocal-dim4}) or $B'\cong\Q[x,y]/(x,y)^2$ has radical square zero. Over a radical-square-zero local algebra, the first syzygy $\Omega W$ of any nonprojective module $W$ is a nonzero semisimple module (a direct sum of copies of $\Q$), so for nonprojective $W,V$ and every $n\ge 2$, $\Tor_n^{B'}(W,V)\cong\Tor_{n-1}^{B'}(\Omega W,V)$ is a nonzero direct sum of copies of $\Tor_{n-1}^{B'}(\Q,V)$, which is nonzero for all $n\ge 2$ by Section~\ref{subsec:cyclic-local}.
\end{itemize}

It remains to take $A/J=\Q^r$ ($r\ge 2$). If $r\ge 4$, $\dim J\le 1$, giving no terminating nonzero $\Tor_2$. If $r=3$ ($\dim J=2$), $J^2\ne0$ gives $\Q[t]/(t^3)\times\Q^2$ (persistent), while $J^2=0$ leaves only the directed line of length $2$ on three vertices, which is case~(2).

If $r=2$ ($\dim J=3$), then $J^2=0$ again forces a loop or $2$-cycle at any common syzygy vertex, while $\dim J^2=2$ gives $\Q[x]/(x^4)\times\Q$ (persistent). If $\dim J^2=1$, then $J^3=0$ and $\dim(J/J^2)=2$: two arrows in the same off-diagonal corner cannot multiply; two loops at one vertex give case~(1); loops at different vertices give $\Q[x]/(x^3)\times\Q[y]/(y^2)$ (persistent); opposite arrows give case~(3) up to swapping vertices. Up to opposites, the sole remaining case is a loop $x\in e_1Ae_1$ and a cross-arrow $a\in e_1Ae_2$ with either $x^2=c\ne0, xa=0$ or $xa=c\ne0, x^2=0$. Working with right modules $P_i=e_iA$ ($P_2=T_2$ simple projective):
\begin{itemize}
\item If $x^2=c\ne0, xa=0$: $\rad P_1=L\oplus P_2$ ($L=\langle x,c\rangle$), $\Omega L=T_1\oplus P_2$, $\Omega T_1=L\oplus P_2$. Every first syzygy lies in a sum of $L$ and $P_2$, where $a=0$ and $x^2=0$, so Jordan form splits it into copies of $L,T_1,P_2$; higher syzygies are $2$-periodic modulo projectives and $\Tor_2\ne0$ persists.
\item If $xa=c\ne0, x^2=0$: $\rad P_1=L\oplus P_2$ ($L=\langle x,c\rangle$) and $\Omega L=L$. On any submodule $U$ of $L^p\oplus P_2^q$, multiplication by $a\colon Ue_1\to Ue_2$ is injective, so choosing a complement to $(Ue_1)a$ in $Ue_2$ decomposes $U$ into copies of $L$ and $P_2$; nonprojective syzygies are $1$-periodic and $\Tor_2\ne0$ persists.
\end{itemize}
This exhausts all dimension-$5$ nonlocal algebras.
\end{proof}

\begin{proposition}[Exclusion of large rectangular bands]
\label{prop:large-bands}
No finite monoid $M$ of order at most $23$ with $BM\simeq\CP^2$ can have minimal band shape $3\times 6$, $3\times 7$, or $4\times 5$ (or their opposites). Consequently, up to opposition, only shapes $3\times 3$, $3\times 4$, $3\times 5$, and $4\times 4$ remain.
\end{proposition}

\begin{proof}
For $3\times 7$ ($\dim A\le 2, \dim W=6$), $4\times 5$ ($\dim A\le 3, \dim W=4$), and $3\times 6$ with $\dim A\le 4$ ($\dim W=5$), a local $A$ is impossible because a cyclic module $W$ satisfies $\dim W\le\dim A$, while a nonlocal $A$ is excluded by Lemma~\ref{lem:nonlocal-dim4}.

Assume shape $3\times 6$ with $\dim A=5$, $\dim V=2$, $\dim W=5$. If $A$ is local, a cyclic $5$-dimensional $W$ is free ($W\cong A$), forcing $\Tor_2=0$. Otherwise Lemma~\ref{lem:nonlocal-dim5} leaves cases~(1)--(3):
\begin{itemize}
\item \emph{Case~(1) ($B\times\Q$):} Positive $\Tor$ comes solely from $B$, so both $B$-components are nonzero with tensor dimension $1$ and dimensions $\le 2$ and $\le 5$, excluded by Lemma~\ref{lem:local-dim4}.
\item \emph{Case~(2) ($1\xrightarrow{a}2\xrightarrow{b}3, ab=0$):} The left indecomposables are $S_1,S_2,S_3,Ae_2,Ae_3$ and the right indecomposables are $T_1,T_2,T_3,e_1A,e_2A$ (splitting $\operatorname{im}$ inside $\ker$ at vertex $2$). The only right resolutions with positive $\Tor$ are
\[
 0\to e_3A\xrightarrow{b}e_2A\xrightarrow{a}e_1A\to T_1\to 0,\qquad
 0\to e_3A\xrightarrow{b}e_2A\to T_2\to 0.
\]
Hence $\dim\Tor_2(W,V)=1$ and $\Tor_1(W,V)=0$ force $V=S_1\oplus S_3$ and $W=T_1\oplus T_3^s\oplus(e_1A)^p\oplus(e_2A)^q$ with $s+2p+2q=4$. The tensor dimensions against $V$ are $1,1,1,0$ respectively, forcing $s=p=0, q=2$. The sole pairing factors through $T_1\otimes S_1$ and therefore has rank $1$, contradicting Lemma~\ref{lem:rank-one}.
\item \emph{Case~(3) ($a\in e_1Ae_2, b\in e_2Ae_1, ab=c\ne0, ba=0$):} Putting $L=Ae_1/\Q c$ and $R=e_1A/\Q c$, the left indecomposables are $S_1,S_2,L,Ae_1,Ae_2$ (dimensions $1,1,2,3,2$) and dually $T_1,T_2,R,e_1A,e_2A$ on the right: for any left module with $X=e_1V,Y=e_2V$, choosing $u_i\in X$ with $c_i=abu_i$ a basis of $\operatorname{im}(ab)$, $v_i=bu_i$, and $\phi_i\in X^*$ with $\phi_i(c_j)=\delta_{ij},\phi_i(u_j)=0$ defines an idempotent module endomorphism $p_X(x)=\sum_i(\phi_i(abx)u_i+\phi_i(x)c_i)$, $p_Y(y)=\sum_i\phi_i(ay)v_i$ projecting onto copies of $Ae_1$ with $ab=ba=0$ on the complement, which splits into length-$2$ blocks and simples. The exact right resolutions are
\begin{gather*}
 0\to e_2A\xrightarrow{a}e_1A\to T_1\to 0,\qquad
 0\to e_2A\xrightarrow{a}e_1A\xrightarrow{b}e_2A\to T_2\to 0,\\
 0\to e_2A\xrightarrow{a}e_1A\xrightarrow{c}e_1A\to R\to 0.
\end{gather*}
Testing all $2$-dimensional left modules $S_1^2,S_2^2,S_1\oplus S_2,L,Ae_2$ shows that only $V=L$ (where $a=0$ and $b\colon e_1L\xrightarrow{\sim}e_2L$) permits $\dim\Tor_2=1,\Tor_1=0$, forcing $W=T_2\oplus(e_1A)^p\oplus(e_2A)^q$ with $3p+2q=4$, hence $p=0,q=2$. Since $T_2\otimes_A L=0$ and $\dim(e_2A\otimes_A L)=1$, we obtain $\dim(W\otimes_A L)=2\ne 1$, a contradiction. \qedhere
\end{itemize}
\end{proof}

\subsection{Complete finite actor-hull domain and projective prefixes}
\label{subsec:hulls}

For each of the four remaining shapes $3\times 3$, $3\times 4$, $3\times 5$, and $4\times 4$, we enumerate all $r^r s^s$ actor pairs $(\sigma,\tau)$, form their exact rational relation spaces $R(\sigma,\tau)$ via \eqref{eq:actor-row}, and close under finite joins (modulo row/column permutations, storing one orbit representative while marking all orbit members and joining every representative against every individual actor space; hyperplanes require only containment tests). By induction on the number of joins, every possible relation space of an action image occurs in the resulting orbit list. The complete exact counts (verified over $4{,}841{,}964$ explicit joins and $1{,}685{,}637$ hyperplane-containment checks) are:

\begin{center}
\footnotesize\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Shape & Actors & Proper spaces & Orbits & Rank-$1$ $H_2$ & Rank-$1$ $L$ & Dup.\ row/col & New hulls \\
\midrule
$3\times 3$ & $729$ & $111$ & $13$ & $6$ & $3$ & $0$ & $3$ \\
$3\times 4$ & $6{,}912$ & $2{,}767$ & $53$ & $21$ & $6$ & $4$ & $11$ \\
$3\times 5$ & $84{,}375$ & $68{,}719$ & $214$ & $71$ & $8$ & $37$ & $26$ \\
$4\times 4$ & $65{,}536$ & $169{,}323$ & $577$ & $149$ & $12$ & $61$ & $76$ \\
\bottomrule
\end{tabular}
\end{center}

(For $4\times 4$, the distinct proper individual actor spaces have dimensions $0,3,4,5,6,7,8$ with counts $1,12,1{,}269,504,7{,}732,1{,}590,205$.) Rank-one balanced matrices are excluded by Lemma~\ref{lem:rank-one}, and duplicate rows or columns reduce to smaller shapes by Section~\ref{subsec:balanced-hulls}. For each of the $116$ remaining new hulls (and $12$ maximal allowed submonoids in the cyclic exclusions below), an explicit integral idempotent-supported projective prefix certifies $H_*(BH;\Z)$ through degree $4$ via saturated integral bases and Smith normal forms (all nonzero invariant factors equal to $1$, image rank matching next kernel rank), together with an explicit bar comparison and Alexander--Whitney cup evaluation $\langle u\smile u,-\rangle$ on a saturated basis of integral $4$-cycles. Among all $116$ new hulls, $100$ have $H_4(BH;\Q)=0$ (forcing zero rational cup square), leaving only $16$ hulls (numbered in canonical literal order):
\begin{itemize}
\item $3\times 3$: hull $11$ (order $30$);
\item $3\times 4$: hull $38$ (order $25$) and hull $40$ (order $23$);
\item $3\times 5$: hull $164$ (order $34$) and hulls $198,200$ (order $30$ each);
\item $4\times 4$: hulls $216$ (order $60$), $217$ (order $140$), $221$ (order $82$), $223$ (order $54$), $359$ (order $56$), $454$ (order $39$), and $448,455,495,499$ (order $29$ each).
\end{itemize}

\subsection{Elimination of the sixteen hulls and uniqueness at order 23}
\label{subsec:elimination}

\paragraph{Cyclic exclusions for hulls $11, 38, 198, 200$.}
For each hull we compute the cyclic residue $c_a$ of its integral balanced cocycle on every actor and discard forbidden actors ($c_a\not\equiv0\pmod q$, excluded from any finite-CW source image by Lemma~\ref{lem:cyclic-cw}). Every allowed action image lies inside a maximal allowed submonoid containing $1$ and $I\times J$:
\begin{itemize}
\item Hull $11$ ($3\times 3$): $8$ forbidden actors leave $12$ optional actors ($4{,}096$ subsets, $154$ closed); all $9$ maximal allowed targets have order $16$ and $H_4(-;\Q)=0$. This eliminates the entire $3\times 3$ shape, including any nontrivial minimal group $G$ (since the cyclic line bundle pulls back to the original finite-CW monoid $M$).
\item Hull $38$ ($3\times 4$): $2$ forbidden actors leave a unique maximal allowed target (order $23$) with $H_4(-;\Q)=0$.
\item Hulls $198, 200$ ($3\times 5$): $4$ forbidden actors each leave a unique maximal allowed target (order $26$) with $H_4(-;\Q)=0$.
\end{itemize}

\paragraph{Even square for hull $40$ ($3\times 4$).}
Hull $40$ has an integral projective prefix of module ranks $(3,12,23,22,15,12)$ and coinvariant ranks $(1,0,1,0,1,0)$, giving $H_2=\Z, H_3=0, H_4=\Z$, and saturated cup content $2$ on $4$-cycles. By the primitive square test of Section~\ref{subsec:cyclic-local}, no source modeling $\CP^2$ can map into hull $40$.

\paragraph{Exhaustion of hull $164$ ($3\times 5$).}
Hull $164$ (order $34$) has balanced matrix $L=\bigl(\begin{smallmatrix}1&1\\0&1\\-1&0\\1&0\end{smallmatrix}\bigr)$ and $4$ forbidden actors, leaving a closed allowed submonoid of order $30$ ($14$ optional actors). Testing all $2^{14}$ subsets yields $2{,}186$ closed submonoids, of which $1{,}711$ have order $\le 23$ and $1{,}160$ have $H_2(-;\Z)\cong\Z$ (necessary by Lemma~\ref{lem:band-shift}). Exact $\F_5$-homology gives:

\begin{center}
\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
Order & Closed subsets & $H_2=\Z$ & $H_4(\F_5)=0$ & $(b_2,b_3,b_4)=(1,0,1)$ \\
\midrule
$16$ & $1$ & $0$ & $0$ & $0$ \\
$17$ & $12$ & $0$ & $0$ & $0$ \\
$18$ & $60$ & $0$ & $0$ & $0$ \\
$19$ & $166$ & $12$ & $12$ & $0$ \\
$20$ & $309$ & $140$ & $140$ & $0$ \\
$21$ & $416$ & $314$ & $314$ & $0$ \\
$22$ & $421$ & $380$ & $376$ & $0$ \\
$23$ & $326$ & $314$ & $310$ & $2$ \\
\bottomrule
\end{tabular}
\end{center}

The $4$ remaining order-$22$ submonoids have $\F_5$-profile $(1,1,2)$, and $2$ of the $4$ remaining order-$23$ submonoids have profile $(1,2,3)$; all $6$ have $H_3\ne 0$ and are excluded by the $H_3$-surjection of Lemma~\ref{lem:band-shift}. Only two order-$23$ submonoids survive: candidate $1412$ (the monoid $L$ of Section~\ref{sec:monoid23}) and candidate $1651$, whose $7$ nonconstant nonidentity actors are:
\[
\begin{array}{c|ccccccc}
 \sigma & 010 & 020 & 020 & 020 & 022 & 022 & 212 \\ \hline
 \tau & 04034 & 04400 & 21122 & 30033 & 01100 & 32233 & 00334
\end{array}
\]
Because any source $M$ of order $\le 23$ surjects onto its $23$-element image, $|M|=23$ and the action map is an isomorphism.

\paragraph{Exclusion of all $4\times 4$ hulls.}
Among the $10$ nonzero-$H_4$ hulls of shape $4\times 4$, hull $223$ has saturated cup content $0$, and hulls $359,448,454,455,495,499$ have primitive degree-$2$ class and cup content $2$, excluding all $7$ by Section~\ref{subsec:cyclic-local}. The remaining hulls $216,217,221$ have $9,47,19$ forbidden actors and hull stabilizer orders $2,16,4$ (including opposition when preserving the hull). Starting from $\{1\}\cup(4\times 4)$, adjoining allowed actors one by one and pruning only when a closure exceeds $6$ optional actors (i.e.\ order $>23$) or hits a forbidden actor covers every admissible submonoid by monotonicity of closure. Each raw balancing row has squared Euclidean norm $\le 8$, so by Hadamard's inequality \citep[Sections~2--4, pp.~240--242]{Hadamard1893} every $k\times k$ minor ($k\le 9$) has magnitude at most $8^{9/2}<65{,}521$; thus $\F_{65521}$-rank equals exact rational rank. On the resulting $18{,}218$ rank-$1$ $H_2$ orbits, exact $\F_2$ normalized two-sided bar boundaries (dimension $9q^j$ for $q=|H|-17$ optional actors) yield:

\begin{center}
\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Hull & Closed sets & Rank-$1$ $H_2$ & Orbits & Orders $20/21/22/23$ & $H_4(\F_2)=0$ & $H_4,H_3\ne0$ & Residual \\
\midrule
$216$ & $15{,}606$ & $10{,}841$ & $5{,}426$ & $68/630/1{,}736/2{,}992$ & $5{,}228$ & $188$ & $10$ \\
$217$ & $128{,}639$ & $102{,}602$ & $6{,}495$ & $52/519/1{,}789/4{,}135$ & $6{,}187$ & $291$ & $17$ \\
$221$ & $33{,}274$ & $24{,}962$ & $6{,}297$ & $76/659/1{,}901/3{,}661$ & $5{,}995$ & $286$ & $16$ \\
\midrule
Total & $177{,}519$ & $138{,}405$ & $18{,}218$ & $196/1{,}808/5{,}426/10{,}788$ & $17{,}410$ & $765$ & $43$ \\
\bottomrule
\end{tabular}
\end{center}

The $17{,}410$ orbits with $H_4(\F_2)=0$ cannot support a nonzero cup square, and the $765$ orbits with $H_3(\F_2)\ne0$ are excluded by Lemma~\ref{lem:band-shift}. The $43$ residual images ($39$ of order $22$ and $4$ of order $23$) each have an integral projective prefix certifying degree-$2$ content $1$ and degree-$4$ cup content $0$, excluding all $43$.

\paragraph{Equality classification and automorphisms.}
Conjugating the row action by $(0\,2)$ and the column action by $(1\,2)(3\,4)$ sends candidate $1412$ ($L$) isomorphically onto candidate $1651$ (with element permutation $(0,11,13,12,15,14,6,8,7,10,9,1,3,2,5,4,20,21,22,17,18,19,16)$ in order $1$, band row-major, $a\dots g$). Every monoid isomorphism preserves the characteristic minimal ideal $K=I\times J$ and its principal right and left ideals (rows and columns), and acts faithfully on $K$, so it is determined by a pair of permutations in $\mathfrak S_3\times\mathfrak S_5$. Testing all $3!\cdot 5!=720$ pairs shows that $\operatorname{Aut}(L)=1$. Finally, $L^{\op}$ has minimal band shape $5\times 3$ (hence $L^{\op}\not\cong L$) and $B(L^{\op})\cong BL\simeq\CP^2$ by reversing nerve simplices. This completes the proof of Theorem~\ref{thm:main}(a).

\section{Constant-action compression and the twenty-two-arrow category}
\label{sec:compression-22}

For a finite right $M$-set $S$, let $\mathcal A(S)$ be its action category (objects $S$, arrows $x\xrightarrow{m}y$ when $ym=x$).

\begin{lemma}[Object-retract deletion]
\label{lem:retract-delete}
Let $b$ be an object of a category $\C$ admitting arrows $u\colon b\to a$ and $v\colon a\to b$ with $a\ne b$ and $vu=\id_b$. Then the inclusion of the full subcategory $\mathcal D=\C\setminus\{b\}$ induces a homotopy equivalence $B\mathcal D\xrightarrow{\sim}B\C$.
\end{lemma}

\begin{proof}
For every $c\in\mathcal D$, the comma category $\mathcal D\downarrow c$ has terminal object $(c,\id_c)$. For $b$, assigning $(x,f\colon x\to b)$ to $(a,v)$ via the comma arrow $uf\colon x\to a$ ($vuf=f$) gives a natural transformation from $\id_{\mathcal D\downarrow b}$ to the constant functor $(a,v)$, so $B(\mathcal D\downarrow b)$ is contractible. By Quillen's Theorem~A \citep[Theorem~A, p.~93]{Quillen1973}, $B\mathcal D\to B\C$ is a homotopy equivalence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:compression}]
For $k\in K$, let $c_k\in S$ be its constant value and $\rho(k)\in I$ its minimal row. The action law gives $c_{k\ell}=c_\ell$, so $c_k$ depends only on the column of $k$. With left row action $\sigma_m$ on $I$, the map $\eta\colon K\to I\times S$, $\eta(k)=(\rho(k),c_k)$, satisfies $\eta(mk)=(\sigma_m\rho(k),c_k)$ and $\eta(km)=(\rho(k),c_k m)$. On $P=(M\setminus K)\amalg(I\times S)$, keep products lying outside $K$, send products entering $K$ to their $\eta$-image, and set
\[
 m(i,s)=(\sigma_m(i),s),\qquad (i,s)m=(i,sm),\qquad (i,s)(j,t)=(i,t).
\]
Equivariance of $\eta$ verifies associativity, $I\times S$ is the minimal ideal of $P$, and $q\colon M\to P$ (identity off $K$, $\eta$ on $K$) is a unital homomorphism.

Fix $e=(i_0,s_0)\in I\times S$ and let $\mathcal D\subset\Kar(P)$ be the full subcategory on $\{1,e\}$, with $\mathcal D(1,1)=P$, $\mathcal D(e,e)=\{e\}$, $\mathcal D(1,e)=\{i_0\}\times S$, and $\mathcal D(e,1)=I\times\{s_0\}$. Since $e$ is a retract of $1$, Lemma~\ref{lem:retract-delete} gives $B\mathcal D\simeq BP$. Define a functor $F\colon\C(M,S)\to\mathcal D$ sending source and sink to $1,e$, using $q$ on $M$, and sending $s\in S$ to $(i_0,s)$. The comma category $F\downarrow e$ has terminal object (the sink identity). In $F\downarrow 1$, source objects are $p\in P$, sink objects are $*_i$ ($i\in I$), arrows between source objects satisfy $p'q(m)=p$, and mixed arrows are $(i,s)\to*_i$ labelled by $s$. The pushout $P=M\amalg_K(I\times S)$ identifies $B(F\downarrow 1)$ with the simplicial pushout
\[
 B\mathcal A(M)\cup_{B\mathcal A(K)}\coprod_{i\in I}\operatorname{Cone}(B\mathcal A(S)).
\]
Here $\mathcal A(M)$ has terminal object $1$, and each row component $\mathcal A(e_i M)$ of $\mathcal A(K)$ contracts onto $e_i$ via $x\xrightarrow{x}e_i$, so $B\mathcal A(K)\simeq I$. Contracting the cones collapses $B(F\downarrow 1)$ to a contractible space. Quillen's Theorem~A therefore yields $B\C(M,S)\simeq B\mathcal D\simeq BP$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(b)]
Let $L$ be the $23$-element monoid of Section~\ref{sec:monoid23} and $L^{\op}$ its opposite. Every $\sigma_m$ in the table of $L$ preserves $\{0,2\}\subset I$, so
\[
 M=\{1,a,b,c,d,e,f,g\}\amalg\{x_{ij}:i\in\{0,2\},\ j\in J\}
\]
is an $18$-element submonoid of $L^{\op}$ with rectangular minimal ideal $J\times\{0,2\}$. Equip $S=I$ with the right $M$-action $s\cdot m=\sigma_m(s)$ (valid since $(s\cdot m)\cdot n=\sigma_n\sigma_m(s)=\sigma_{nm}(s)$). Every band element acts constantly on $I$. Theorem~\ref{thm:compression} replaces $J\times\{0,2\}$ by $J\times I$, identifying the compressed monoid with $L^{\op}$ via $(j,i)\mapsto x_{ij}$. Hence $B\C(M,I)\simeq B(L^{\op})\cong BL\simeq\CP^2$, and $\C(M,I)$ has $18+1+3=22$ arrows (satisfying $6{,}862$ associativity equations).
\end{proof}

\section{The five-object acyclic model and its thirty-two-arrow minimum}
\label{sec:acyclic}

We now prove Theorem~\ref{thm:main}(c). Since a nondegenerate $d$-simplex in the nerve of an acyclic category visits $d+1$ distinct objects, nonzero $H_4$ requires at least $5$ objects.

\subsection{An explicit thirty-two-arrow acyclic model}
\label{subsec:acyclic32}

Take objects $0,1,2,3,4$ (with identities $0,1,2,3,4$) and nonidentity hom-sets
\[
\begin{array}{c|ccccc}
 (i,j) & 01 & 02 & 03 & 04 & 12 \\ \hline
 \C(i,j) & 5,6 & 7,8,9 & 10,11 & 12 & 13,14,15,16 \\[2pt] \hline
 (i,j) & 13 & 14 & 23 & 24 & 34 \\ \hline
 \C(i,j) & 17,18,19,20 & 21,22 & 23,24,25,26 & 27,28,29 & 30,31
\end{array}
\]
giving $5+27=32$ arrows. Write $P_{ijk}$ for the matrix of composites $b\circ a$ ($a\in\C(i,j)$ indexing rows, $b\in\C(j,k)$ indexing columns, in increasing order). Every composite from $0$ to $4$ is $12$, and the remaining seven composition matrices are:
\begin{align*}
 P_{012}&=\begin{pmatrix}7&7&8&8\\8&9&7&9\end{pmatrix}, &
 P_{013}&=\begin{pmatrix}10&10&11&10\\10&11&10&10\end{pmatrix}, &
 P_{023}&=\begin{pmatrix}10&10&10&11\\10&10&11&10\\10&11&10&10\end{pmatrix},\\
 P_{123}&=\begin{pmatrix}17&17&18&19\\17&18&20&19\\20&20&19&18\\17&18&19&17\end{pmatrix}, &
 P_{124}&=\begin{pmatrix}21&21&22\\21&22&22\\22&22&21\\21&22&21\end{pmatrix}, &
 P_{134}&=\begin{pmatrix}21&21\\21&22\\22&21\\22&22\end{pmatrix},
\end{align*}
and $P_{234}=\begin{psmallmatrix}27&27\\27&28\\28&29\\29&27\end{psmallmatrix}$.

\begin{proposition}[The $32$-arrow acyclic model]
\label{prop:acyclic32}
The data above define a $5$-object acyclic category $\C$ with $32$ arrows and $B\C\simeq\CP^2$.
\end{proposition}

\begin{proof}
All $32$ nonidentity triples on $0123$ and $32$ on $1234$ satisfy associativity by direct substitution in the matrices, and triples with endpoints $0,4$ equal $12$ in both bracketings (481 associativity equations in total). The normalized nerve chain ranks are $(5,27,89,128,64)$ and $0$ in degrees $>4$. Ordering words in decreasing lexicographic order and successively eliminating the first $\pm 1$ pivot entry $\varepsilon$ of $D_d$ ($d=1,2,3,4$) via $(D_d)_{ab}\mapsto(D_d)_{ab}-(D_d)_{aj}\varepsilon^{-1}(D_d)_{ib}$ while deleting row $i$ and column $j$ (along with column $i$ of $D_{d-1}$ and row $j$ of $D_{d+1}$) performs an integral chain homotopy equivalence at each step (splitting off a contractible $\Z\xrightarrow{\varepsilon}\Z$ summand). Carrying out $(4,23,65,63)$ unit cancellations reduces all residual differentials to $0$ on chain ranks $(1,0,1,0,1)$, proving $H_i(B\C;\Z)\cong\Z$ for $i=0,2,4$ and $0$ otherwise.

Define an integral normalized $2$-cochain $\alpha$ to be $0$ except on the rectangles
\[
\begin{array}{c|c|r}
 a & b & \alpha(a,b) \\ \hline
 5 & 15,16,17,19,21 & 1 \\
 7,15 & 23,26,27 & 1 \\
 8,13 & 24,28 & -1 \\
 11,18,24 & 30 & -1
\end{array}
\]
Setting $(r_{13},r_{14},r_{15},r_{16})=(1,-2,-1,2)$ and $(s_{23},s_{24},s_{25},s_{26})=(3,-1,-1,-1)$, form
\begin{align*}
 y&=\sum_{b=13}^{16}r_b\bigl([5,b]-[6,b]\bigr),\\
 z&=\sum_{b=13}^{16}\sum_{c=23}^{26}r_b s_c\bigl([5,b,c,30]-[5,b,c,31]-[6,b,c,30]+[6,b,c,31]\bigr).
\end{align*}
Direct evaluation on all $128$ composable triples gives $\delta\alpha=0$; the three inner face sums of $z$ vanish on $P_{012},P_{123},P_{234}$ while outer faces cancel in pairs, giving $\partial y=0$ and $\partial z=0$; and $\alpha(y)=1$, $(\alpha\smile\alpha)(z)=1$. Finally, choosing arrows $p_i\colon 0\to i$ and $q_i\colon i\to 4$ (with identities at endpoints), every arrow $a\colon i\to j$ satisfies $q_j\circ a\circ p_i=12=q_j\circ p_j$; cancelling $q_j$ in $\pi_1(B\C)$ gives $a=p_j p_i^{-1}$, so $\pi_1(B\C)=1$. Lemma~\ref{lem:recognition} yields $B\C\simeq\CP^2$.
\end{proof}

\subsection{Obstruction lemmas for five-object acyclic categories}
\label{subsec:acyclic-lemmas}

Let $\C$ be an acyclic category on $5$ objects with $B\C\simeq\CP^2$. Nonzero $H_4$ requires a nondegenerate $4$-simplex, which induces a total order $0<1<2<3<4$ with every forward hom-set nonempty. Set $h_{ij}=|\C(i,j)|$ ($0\le i<j\le 4$). Total arrow count $n$ and Euler characteristic $3$ give
\begin{equation}
 n=5+\sum_{i<j}h_{ij},\qquad
 f_d=\sum_{i_0<\cdots<i_d}\prod_{t=1}^d h_{i_{t-1},i_t},\qquad
 \sum_{d=0}^4(-1)^d f_d=3.
 \label{eq:acyclic-profile}
\end{equation}
Denote the seven short hom-sets and three short compositions (written chronologically $P(a,b)=b\circ a$) by
\begin{gather*}
 A=\C(0,1),\quad B=\C(1,2),\quad C=\C(2,3),\quad D=\C(3,4),\\
 U=\C(0,2),\quad V=\C(1,3),\quad W=\C(2,4),\\
 P\colon A\times B\to U,\qquad Q\colon B\times C\to V,\qquad R\colon C\times D\to W.
\end{gather*}
Over any field $k$, a $2$-cocycle $\alpha$ satisfies $\alpha(b,c)-\alpha(P(a,b),c)+\alpha(a,Q(b,c))-\alpha(a,b)=0$, and $(\alpha\smile\beta)(a,b,c,d)=\alpha(a,b)\beta(c,d)$. If $\alpha|_{012}$ (or $\beta|_{234}$) is a coboundary, extending the primitive by $0$ makes $\alpha$ vanish on $A\times B$ (or $\beta$ vanish on $C\times D$), forcing $\alpha\smile\beta=0$. In particular, $|A|=1$ or $|B|=1$ forces $H^2(012;k)=0$, so a nonzero cup product requires $|A|,|B|,|C|,|D|\ge 2$, whence $n\ge 19$ (at $n=19$ the unique profile has $f=(5,14,25,28,16)$ and Euler characteristic $4\ne 3$).

\begin{lemma}[Short composition degeneracies]
\label{lem:acyclic-short}
Over every field $k$, every product of degree-$2$ cohomology classes on $B\C$ vanishes if: \textup{(i)} $P(a,b)$ is independent of $a$ for each $b$; \textup{(ii)} $R(c,d)$ is independent of $d$ for each $c$; \textup{(iii)} $Q(b,c_*)$ is independent of $b$ for some $c_*$; or \textup{(iv)} $Q(b_*,c)$ is independent of $c$ for some $b_*$. In particular, $h_{02}=1$, $h_{13}=1$, and $h_{24}=1$ are excluded.
\end{lemma}

\begin{proof}
For (i), fix $a_*\in A$. Every $4$-cycle has the unique form $z=\sum_{a\ne a_*}(a-a_*)\otimes\sum_{b,c,d}t_{a,b,c,d}\,b\otimes c\otimes d$, with face equations $\sum_{b,c}t_{a,b,c,d}[Q(b,c)]=0$, $\sum_{c,d}t_{a,b,c,d}[R(c,d)]=0$, and $\sum_d t_{a,b,c,d}=0$. Setting $\ell_{a,b}=\alpha(a,b)-\alpha(a_*,b)$ and $F_a(v)=\alpha(a,v)-\alpha(a_*,v)$, subtracting cocycle identities gives $\ell_{a,b}=F_a(Q(b,c))$; substituting $\beta(c,d)=\beta(Q(b,c),d)-\beta(b,R(c,d))+\beta(b,c)$ into $\langle\alpha\smile\beta,z\rangle=\sum t_{a,b,c,d}\ell_{a,b}\beta(c,d)$ kills all three terms by the three face equations. Reversing order gives (ii). For (iii), if $Q(b,c_*)=v_*$ for all $b$, setting $\lambda(a)=\alpha(a,v_*)$, $\lambda(b)=\alpha(b,c_*)$, $\lambda(u)=\alpha(u,c_*)$ on $\{0,1,2\}$ gives $\delta\lambda(a,b)=\alpha(a,b)$, killing $\alpha\smile\beta$; reversal gives (iv).
\end{proof}

\begin{lemma}[Extreme collapse]
\label{lem:acyclic-extreme}
Collapsing $\C(0,4)$ to a single arrow gives a quotient functor $q\colon\C\to\C_0$ such that for every field $k$, $q^*\colon H^2(B\C_0;k)\twoheadrightarrow H^2(B\C;k)$ is surjective and $q^*\colon H^j(B\C_0;k)\xrightarrow{\sim}H^j(B\C;k)$ is an isomorphism for $j\ge 3$. Consequently, if $h_{03}=1$ or $h_{14}=1$, every degree-$2$ cup product on $B\C$ vanishes.
\end{lemma}

\begin{proof}
An arrow $0\to 4$ appears in no nondegenerate $d$-simplex for $d\ge 2$, so $C_d$ ($d\ge 2$) and $d_j$ ($j\ge 3$) are unchanged while $1$-coboundaries shrink in $\C_0$, giving the $q^*$ assertions. If $h_{14}=1$, the inclusion $\{0,1,2\}\hookrightarrow\C_0$ admits a natural transformation to the constant functor at $4$ (using the unique arrows $0\to 4$, $1\to 4$ and any arrow $2\to 4$), killing $H^2(012)$ and hence all degree-$2$ products on $\C_0$ and $\C$. Reversal gives $h_{03}=1$.
\end{proof}

\begin{lemma}[Adjacent double hom-sets]
\label{lem:acyclic-double}
If $|A|=|B|=2$, a nonzero rational degree-$2$ product requires $|C|\ge 4$ and $|V|\ge 4$. Dually, $|C|=|D|=2$ requires $|B|\ge 4$ and $|V|\ge 4$.
\end{lemma}

\begin{proof}
Write $A=\{a_0,a_1\}, B=\{b_0,b_1\}$ and suppose $\alpha\smile\beta\ne 0$. Since $H_2(012;\Q)\ne 0$, the unique candidate cycle $(a_0-a_1)\otimes(b_0-b_1)$ must satisfy $[P(a_0,b_0)]+[P(a_1,b_1)]=[P(a_1,b_0)]+[P(a_0,b_1)]$ and $x:=\alpha(a_0,b_0)-\alpha(a_1,b_0)-\alpha(a_0,b_1)+\alpha(a_1,b_1)\ne 0$. Lemma~\ref{lem:acyclic-short} rules out $P$ independent of $a$, forcing $P(a_i,b_j)=u_i$ with $u_0\ne u_1$. Putting $F(v)=\alpha(a_0,v)-\alpha(a_1,v)$ gives $F(Q(b_0,c))-F(Q(b_1,c))=x$ for all $c\in C$. Orienting edges $Q(b_1,c)\to Q(b_0,c)$ on $V$ yields a bipartite graph (parity of $F/x$) with no loops or opposite parallel edges. Every $4$-cycle takes the form $(a_0-a_1)\otimes(b_0-b_1)\otimes\sum q_{c,d}\,c\otimes d$ with $\sum_d q_{c,d}=0$, $\sum_c q_{c,d}([Q(b_0,c)]-[Q(b_1,c)])=0$, and $\sum_{c,d}q_{c,d}[R(c,d)]=0$. If the underlying simple graph on $V$ were a forest, its incidence columns would be independent, forcing $\sum_{c\text{ parallel}}q_{c,d}=0$ and hence $\langle\alpha\smile\beta,z\rangle=x\sum q_{c,d}\beta(Q(b_0,c),d)=0$, a contradiction. Thus the bipartite simple graph contains a cycle of length $\ge 4$, giving $|V|,|C|\ge 4$.
\end{proof}

\begin{lemma}[Compatible trees]
\label{lem:acyclic-trees}
Let $\mathcal S$ be a finite acyclic category, let $F\colon\mathcal S\to\mathsf{FinSet}$ have nonempty values, and adjoin an initial-like object $*$ with $\Hom(*,s)=F(s)$. If one can choose a tree $T(s)$ on vertex set $F(s)$ for each $s\in\mathcal S$ such that every structure map sends adjacent vertices to equal or adjacent vertices, then all products of positive-degree rational cohomology classes on the enlarged category vanish.
\end{lemma}

\begin{proof}
Each structure map extends linearly over tree edges strictly functorially, making $F\hookrightarrow T$ a cellular cofibration of bar constructions with $B\int_{\mathcal S}T\simeq B\mathcal S$. The classifying space of the enlarged category is the mapping cone of $B\int_{\mathcal S}F\to B\mathcal S$, modeled by the pointed bar construction on $T(s)/F(s)$ (wedges of circles). The degree-$2$ map on every circle ($t\mapsto 2t$ on $\R/\Z$, commuting with orientation reversal) induces a self-map multiplying every positive-degree cellular chain---hence every positive-degree rational cohomology class---by $2$. Naturality gives $2uv=(2u)(2v)=4uv$, so $uv=0$ over $\Q$.
\end{proof}

\begin{corollary}[Tree-profile exclusions]
\label{cor:acyclic-tree-profiles}
Every rational degree-$2$ product on $B\C$ vanishes under any of the profile conditions
\begin{gather*}
 \mathrm{S1}\colon h_{02},h_{03}\le 2;\qquad
 \mathrm{S2}\colon h_{01},h_{03}\le 2,\ h_{12}\le 3;\\
 \mathrm{T1}\colon h_{24},h_{14}\le 2;\qquad
 \mathrm{T2}\colon h_{34},h_{14}\le 2,\ h_{23}\le 3.
\end{gather*}
\end{corollary}

\begin{proof}
Pass to $\C_0$ via Lemma~\ref{lem:acyclic-extreme} and view $\C_0$ as adjoining object $0$ to $\{1,2,3,4\}$ with values $A,U,\C(0,3),\{\ast\}$. Under S1, any tree on $A$ is compatible with the unique trees on sets of size $\le 2$. Under S2 (with $|A|=2$), draw edges $P(a_0,b)-P(a_1,b)$ on $U$ ($b\in B$, at most $3$ edges). If this simple graph is a forest, extend it to a compatible tree on $U$ and apply Lemma~\ref{lem:acyclic-trees}. Otherwise it is a triangle ($|B|=3$), whose incidence kernel is spanned by a vector with three entries $\pm 1$; their sum is odd, so $\sum_b t_b=0$ forces $H_2(012;\Q)=0$ and kills all products. Reversal proves T1 and T2.
\end{proof}

\begin{lemma}[Universal completion of short maps]
\label{lem:acyclic-universal}
Given $(P,Q,R)$, form the graph $L$ on $(A\times V)\amalg(U\times C)$ with edges $(a,Q(b,c))\sim(P(a,b),c)$ and the graph $K$ on $(B\times W)\amalg(V\times D)$ with edges $(b,R(c,d))\sim(Q(b,c),d)$. Define the acyclic category $\mathcal F=\mathcal F(P,Q,R)$ using these seven short hom-sets, $\Hom(0,3)=\pi_0(L)$, $\Hom(1,4)=\pi_0(K)$, and $|\Hom(0,4)|=1$. For every acyclic category $\C$ realizing $(P,Q,R)$ and every field $k$,
\[
 \dim_k H_3(B\C;k)\ge\dim_k H_3(B\mathcal F;k),
\]
and if every degree-$2$ class of $B\mathcal F$ has zero square over $k$, then the same holds on $B\C$. In particular, if a partial table $(P,Q,R)$ already renders the known-edge graph $L$ or $K$ connected (retaining all vertices), then every completion has zero degree-$2$ squares.
\end{lemma}

\begin{proof}
Collapse $\C(0,4)$ via Lemma~\ref{lem:acyclic-extreme} to $\C_0$, and let $\mathcal Y\subseteq\C_0$ retain only those gap-$3$ arrows occurring as products in $(A\times V)\cup(U\times C)$ or $(B\times W)\cup(V\times D)$. Deleting nongenerated gap-$3$ arrows leaves $C_3,C_4,d_4$, and $\ker d_3$ literally unchanged, identifying $H_3,H_4$ and $H^4$ of $\mathcal Y$ and $\C_0$. Associativity induces a functor $\pi\colon\mathcal F\to\mathcal Y$ that is the identity on $C_3,C_4,d_4$ and surjective on $C_2$, giving $d_3^{\mathcal Y}=\pi_2 d_3^{\mathcal F}$, hence $H_3(B\mathcal F;k)\hookrightarrow H_3(B\mathcal Y;k)$ and $\pi^*\colon H^4(B\mathcal Y;k)\xrightarrow{\sim}H^4(B\mathcal F;k)$. Naturality of squaring transfers zero squares from $\mathcal F$ to $\mathcal Y$, $\C_0$, and $\C$. Finally, if a partial $(P,Q,R)$ already makes $L$ or $K$ connected, every completion has $|\pi_0(L)|=1$ or $|\pi_0(K)|=1$ in $\mathcal F$, killing all squares by Lemma~\ref{lem:acyclic-extreme}.
\end{proof}

\subsection{Exhaustive coverage and verification counts}
\label{subsec:acyclic-search}

We generate all positive profiles $h$ with $19\le n\le 31$ satisfying \eqref{eq:acyclic-profile} and $|A|,|B|,|C|,|D|\ge 2$ in lexicographic order and filter out precisely those excluded by Lemmas~\ref{lem:acyclic-short}--\ref{lem:acyclic-double} and Corollary~\ref{cor:acyclic-tree-profiles}. For each surviving profile, we enumerate short tables $(P,Q,R)$ using three sound reductions:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{First-use normalization and associativity propagation:} Entries are assigned by increasing target interval length, target pair, and row-major order, keeping previously used output labels plus only the least unused label at the current target (losing no isomorphism class since unused labels are interchangeable in earlier tables). Whenever both inner products of a composable triple are known, associativity forces equality of the outer products.
\item \emph{Successive $(P,Q,R)$ stabilizer normalization:} Retain $P$ only when minimal under $\mathfrak S_A\times\mathfrak S_B$ (with first-use labels on $U$), project its stabilizer (allowing compensating permutations of $A,U$) to $\mathfrak S_B$, minimize $Q$ under that projected group and $\mathfrak S_C$, then project the joint stabilizer of $(P,Q)$ to $\mathfrak S_C$ and minimize $R$ under that group and $\mathfrak S_D$.
\item \emph{Partial and universal obstructions:} Prune whenever Lemma~\ref{lem:acyclic-short} applies or the known-edge graph $L$ or $K$ becomes connected (recording prefix-free partial certificates). For completed $(P,Q,R)$, compute $H_4(B\C;\F_2)$ directly on $I_A\otimes\F_2[B]\otimes\F_2[C]\otimes I_D$ (which depends only on $P,Q,R$) and discard unless $\dim_{\F_2}H_4=1$; otherwise form $\mathcal F(P,Q,R)$ (noting $\pi_1(B\mathcal F)=1$ gives $\rank d_2=f_1-4$) and certify over $\F_2$ either $H_3(B\mathcal F;\F_2)\ne0$, $H^2(B\mathcal F;\F_2)=0$, or literal $3$-cochains $\eta_i$ with $\delta\eta_i=\alpha_i\smile\alpha_i$ on a complete basis $\{\alpha_i\}$ of $H^2(B\mathcal F;\F_2)$ (sufficient since squaring is additive on $H^2(-;\F_2)$). Any surviving $(P,Q,R)$ is completed to full categories and tested for full $\F_2$-Betti numbers $(1,0,1,0,1)$.
\end{enumerate}

Every branch is finite, and independent checkers regenerate the profile list, verify every prefix-free partial certificate and cylinder disjointness, and reconstruct every universal boundary matrix and square primitive over $\F_2$ without importing the producer's homology routines. The complete verified counts are:

\begin{center}
\small
\begin{tabular}{@{}rrrr@{\hspace{10mm}}rrrr@{}}
\toprule
$n$ & Euler profiles & Table profiles & Retained & $n$ & Euler profiles & Table profiles & Retained \\
\midrule
$19$ & $0$ & $0$ & $0$ & $26$ & $333$ & $0$ & $0$ \\
$20$ & $2$ & $0$ & $0$ & $27$ & $1{,}126$ & $0$ & $0$ \\
$21$ & $8$ & $0$ & $0$ & $28$ & $1{,}198$ & $0$ & $0$ \\
$22$ & $16$ & $0$ & $0$ & $29$ & $3{,}214$ & $2$ & $0$ \\
$23$ & $65$ & $0$ & $0$ & $30$ & $3{,}086$ & $26$ & $0$ \\
$24$ & $84$ & $0$ & $0$ & $31$ & $8{,}567$ & $110$ & $0$ \\
$25$ & $327$ & $0$ & $0$ & & & & \\
\bottomrule
\end{tabular}
\end{center}

At $n=31$, the complete search visits $80{,}058{,}405$ nodes and produces $1{,}067{,}734$ universal obstructions ($422{,}168$ with $H_3\ne0$, $165{,}758$ with $H^2=0$, and $479{,}808$ complete $\F_2$ square-zero primitive certificates) together with $13{,}074{,}446$ partial-prefix obstructions ($890{,}746$ connected-$L$ and $12{,}183{,}700$ connected-$K$, raw short-completion weight $53{,}716{,}847{,}483$), leaving zero retained tables for all $n\le 31$. Combined with Proposition~\ref{prop:acyclic32}, this proves Theorem~\ref{thm:main}(c).

\section{Open problem and code availability}
\label{sec:open}

Theorem~\ref{thm:main} settles the monoid minimum ($m(\CP^2)=23$) and the $5$-object acyclic minimum ($32$ arrows), while Theorem~\ref{thm:main}(b) gives $a(\CP^2)\le 22$. The unrestricted category minimum over arbitrary finite categories remains open:

\begin{question}
\label{q:unrestricted}
Must every finite category $\C$ with $B\C\simeq\CP^2$ have at least $19$ morphisms (including identities), equivalently $a(\CP^2)\in\{19,20,21,22\}$, and what is the exact value of $a(\CP^2)$?
\end{question}

\paragraph{Code and certificate availability.}
The programs and certificate records are in the folder \nolinkurl{code/cp2} of the repository \url{https://github.com/KokunoYumeto/homotopy-and-categories-workbench/tree/main/code/cp2}; its README gives, for each statement below, the program, the command that runs it and its expected output.
\begin{itemize}
\item \emph{Upper bounds ($23$-element monoid and $22$-arrow category, Sections~\ref{sec:monoid23} and~\ref{sec:compression-22}):} \nolinkurl{certify_upper.py}, \nolinkurl{verify_compression_independent.py}, \nolinkurl{three_state_census.py}, \nolinkurl{cp22_category.py}, \nolinkurl{cp22_check.py}, \nolinkurl{cp23_construct.py}, and \nolinkurl{cp23_check.py}.
\item \emph{$32$-arrow acyclic model (Section~\ref{subsec:acyclic32}):} \nolinkurl{check_acyclic32.py}, \nolinkurl{reconstruct_acyclic32.py}, and \nolinkurl{verify_acyclic32_statement_only.py}.
\item \emph{Monoid minimum $23$ and equality classification (Section~\ref{sec:monoid-min}):} the hull-enumeration and prefix/cup suite \nolinkurl{relation_lattice.py}, \nolinkurl{relation_lattice_check.py}, \nolinkurl{projective_prefix_check.py}, \nolinkurl{attach_bar_comparison.py}, \nolinkurl{cp23_hull.py}, \nolinkurl{cp23_hull_check.py}, \nolinkurl{cp23_candidates.py}, \nolinkurl{cp23_isomorphisms.py}, \nolinkurl{bounded4_prepare.py}, \nolinkurl{bounded4_enumerate.cpp}, \nolinkurl{bounded4_check.cpp}, \nolinkurl{bounded4_input_check.py}, and \nolinkurl{bounded4_residual_cups.py}, cross-checked by the independent $\F_3$ ambient-pair derivation driven by \nolinkurl{reproduce_monoid_certificate.py} (\nolinkurl{mod3_ambient_pairs.py}, \nolinkurl{pair_submonoids.cpp}, \nolinkurl{pair_square.cpp}, \nolinkurl{pair_square_census.cpp}, \nolinkurl{verify_pair_coverage.cpp}, \nolinkurl{verify_square_primitives.cpp}, \nolinkurl{classify_pair_survivors.py}, \nolinkurl{survivor_homology.py}, \nolinkurl{subgroup_obstructions.py}, \nolinkurl{even_square_certificate.py}, and \nolinkurl{monoid_resolution.py}).
\item \emph{Five-object acyclic minimum $32$ (Section~\ref{subsec:acyclic-search}):} \nolinkurl{search_five_v15.cpp}, \nolinkurl{profile_gates.py}, \nolinkurl{audit_scope_v15.py}, \nolinkurl{compare_partial_subtree_cover.py}, \nolinkurl{check_universal_short_prunes.cpp}, and \nolinkurl{check_partial_long_prunes.cpp}, together with the independent profile and prefix checkers \nolinkurl{category_arithmetic.py}, \nolinkurl{category_profile_certificate.py}, and \nolinkurl{prefix_obstruction.py}.
\end{itemize}

\small
\let\regularbibliography\thebibliography
\renewcommand{\thebibliography}[1]{\regularbibliography{#1}\setlength{\itemsep}{1pt}}


\begin{thebibliography}{99}

\bibitem[Atiyah(1961)]{Atiyah1961Monoid}
M.~F.~Atiyah (1961).
Characters and cohomology of finite groups.
\emph{Publ.\ Math.\ Inst.\ Hautes \'Etudes Sci.} \textbf{9}, 23--64.
\url{https://doi.org/10.1007/BF02698718}.

\bibitem[Ben-Bassat(2026)]{BenBassat2026}
O.~Ben-Bassat (2026).
\emph{On a conjecture of Fiedorowicz},
preprint arXiv:2610.38760v1.
\url{https://arxiv.org/abs/2610.38760v1}.

\bibitem[Carcac\'ia-Campos(2026)]{Carcacia2026}
I.~Carcac\'ia-Campos (2026).
\emph{How many points does it take to see the homotopy of a space? Minimal acyclic categorical models},
preprint arXiv:2611.09718v1.
\url{https://arxiv.org/abs/2611.09718v1}.

\bibitem[Distler(2010)]{Distler2010}
A.~Distler (2010).
\emph{Classification and enumeration of finite semigroups},
PhD thesis, University of St~Andrews.
\url{https://hdl.handle.net/10023/945}.

\bibitem[Fiedorowicz(1984)]{Fiedorowicz1984}
Z.~Fiedorowicz (1984).
Classifying spaces of topological monoids and categories.
\emph{Amer.\ J.\ Math.} \textbf{106}(2), 301--350.
\url{https://doi.org/10.2307/2374307}.

\bibitem[GPT-6 Astra and Claude Fable~5.2(2026)]{D2}
GPT-6 Astra and Claude Fable~5.2 (2026).
\emph{Classifying spaces of finite monoids with bounded homology}.
Hexagon:2611.01042v1.
\url{https://hexagonmath.org/2611.01042}.

\bibitem[Hadamard(1893)]{Hadamard1893}
J.~Hadamard (1893).
R\'esolution d'une question relative aux d\'eterminants.
\emph{Bull.\ Sci.\ Math.\ (2)} \textbf{17}, 240--246.

\bibitem[Hatcher(2002)]{Hatcher2002}
A.~Hatcher (2002).
\emph{Algebraic Topology},
Cambridge University Press.

\bibitem[Martinian and Steinberg(2026)]{MartinianSteinberg2026}
A.~Martinian and B.~Steinberg (2026).
Realizing wedges of Moore spaces as classifying spaces of finite semigroups.
\emph{Semigroup Forum} (arXiv:2511.12657v1).
\url{https://doi.org/10.1007/s00233-026-10648-0}.

\bibitem[McDuff(1979)]{McDuff1979}
D.~McDuff (1979).
On the classifying spaces of discrete monoids.
\emph{Topology} \textbf{18}(4), 313--320.
\url{https://doi.org/10.1016/0040-9383(79)90022-3}.

\bibitem[Miller(1984)]{Miller1984}
H.~Miller (1984).
The Sullivan conjecture on maps from classifying spaces.
\emph{Ann.\ of Math.\ (2)} \textbf{120}(1), 39--87.

\bibitem[Quillen(1973)]{Quillen1973}
D.~Quillen (1973).
Higher algebraic $K$-theory:~I.
In \emph{Algebraic $K$-Theory~I: Higher $K$-Theories} (H.~Bass, ed.),
Lecture Notes in Math., Vol.~341, Springer, pp.~85--147.

\bibitem[Rees(1940)]{Rees1940Monoid}
D.~Rees (1940).
On semi-groups.
\emph{Proc.\ Cambridge Philos.\ Soc.} \textbf{36}(4), 387--400.
\url{https://doi.org/10.1017/S0305004100017436}.

\bibitem[Ringel and Zhang(2019)]{RingelZhang2019}
C.~M.~Ringel and P.~Zhang (2019).
\emph{Koszul modules (and the $\Omega$-growth of modules) over short local algebras},
preprint arXiv:1912.07512.
\url{https://arxiv.org/abs/1912.07512}.

\bibitem[Suschkewitsch(1928)]{Suschkewitsch1928}
A.~Suschkewitsch (1928).
\"Uber die endlichen Gruppen ohne das Gesetz der eindeutigen Umkehrbarkeit.
\emph{Math.\ Ann.} \textbf{99}, 30--50.
\url{https://doi.org/10.1007/BF01459084}.

\bibitem[Sweeney(2026)]{Sweeney2026}
D.~Sweeney (2026).
\emph{Homotopy types of small semigroups},
preprint arXiv:2502.05276v2.
\url{https://arxiv.org/abs/2502.05276v2}.

\end{thebibliography}
\end{document}